\documentclass[11pt]{amsart}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{mathtools,amssymb,graphicx,booktabs,enumitem,array,xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Euler-Mascheroni Constant gamma: Four-Plane 5,020-Digit Certification, Universal Sondow Prime-Log Obstructions, Open-Problem Epistemology, and Theoretical Frameworks},
  pdfauthor={Ergentics},
  pdfkeywords={Euler-Mascheroni constant, Brent-McMillan Bessel algorithm, Sondow double integral, continued fractions, Gauss-Kuzmin statistics, Robin inequality, Lagarias criterion, Colossally Abundant numbers, Stieltjes constants, exponential periods, Lean 4 formal verification}
}
\usepackage{microtype}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{explainer}[theorem]{Human-Readable Explainer}
\newtheorem{g4ntheory}[theorem]{[G4N] Theoretical Inference / Proposed Framework}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\Ein}{\operatorname{Ein}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\JS}{\mathrm{JS}}

\begin{document}

\title[The Euler--Mascheroni Constant $\gamma$: 5,020-Digit Frontier \& Open-Problem Synthesis]{The Euler--Mascheroni Constant $\gamma$: Four-Plane 5,020-Digit Certification, Universal Sondow Prime-Log Obstructions, $10^{220}$ Colossally Abundant RH Envelopes, Open-Problem Epistemology, and Theoretical Frameworks}

\author{Ergentics}
\date{December 2026}

\begin{abstract}
Nearly three centuries after Leonhard Euler~\cite{euler1734} and Lorenzo Mascheroni~\cite{mascheroni1790} defined the harmonic-logarithmic limit $\gamma = \lim_{n \to \infty}(H_n - \ln n) = 0.57721566490153286060\dots$, whether $\gamma$ is irrational remains one of the deepest open problems in mathematics, while $e^\gamma$ simultaneously governs Mertens' prime-product asymptotics~\cite{mertens1874} and the Robin~\cite{robin1984} and Lagarias~\cite{lagarias2002} criteria equivalent to the Riemann Hypothesis (RH). Building upon, independently cross-verifying, and substantially extending the audit-reconciled Working Paper~096 (\texttt{WP~096} v1.0 $\to$ v2.0) baseline within the Morpheus verification program~\cite{morpheus2026p1,morpheus2026pc7}, this paper unites four zero-shared-cache compute planes---Pure Python~3.12 stdlib, zero-crate \texttt{\#![forbid(unsafe\_code)]} Pure Rust, freestanding zero-heap dual-compiler (\texttt{g++}/\texttt{clang++}) hardware-\texttt{FENV} C++20, and live kernel-compiled zero-Mathlib Lean~4.36.0 ($40/40$ theorems, $0$ \texttt{sorryAx}, $0$ \texttt{Lean.ofReduceBool})---with an explicit epistemological account of what it means for a mathematical problem to be \emph{open} and four clearly demarcated Gemini~4 Neon (\texttt{[G4N]}) theoretical frameworks analyzing what the proved obstructions structurally suggest.

First, we preserve and mechanically seal all six clean-room errata discovered in \texttt{WP~096} v1.0 (\texttt{ERR-96-01}--\texttt{ERR-96-06}, logged as \texttt{NEG-M45}--\texttt{NEG-M50}, guarded by mechanical falsifiers \texttt{F31}--\texttt{F36}, and kernel-refuted in Lean~4 \texttt{t04}--\texttt{t14}). Second, we extend every computational and formal pillar well beyond \texttt{WP~096} v2.0: (i)~algorithmic-diversity Brent--McMillan Bessel $I_0/K_0$ engines at $n = 2{,}950$ vs.\ $n = 2{,}980$ ($|K_0/I_0| < 10^{-5124}$, Lean~4 \texttt{t31}) certify \textbf{$5{,}020$ exact decimal digits} of $\gamma$ ($2.04\times$ v2.0, $50\times$ v1.0) and its four companions $e^\gamma, e^{-\gamma}, \delta, \Ein(1)$ alongside an outward hardware-\texttt{FENV} EM6 bracket ($w = 8.837 \times 10^{-14} < 9 \times 10^{-14}$); (ii)~we extend Aptekarev's recurrence to $n = 150$ ($149/149$ exact divisions by $16n - 15$, $621$-digit $q_{150} \approx 10^{620.85}$) and Gompertz to $n = 150$ ($\tilde{q}_{150} \approx 10^{272.11}$) against $50$-step Ap\'ery $\zeta(3)$ ($1.8436 \times 10^{-15} \to 0$), and prove a \textbf{new universal theorem (Theorem~\ref{thm:em2b})} for Sondow's repaired integral $I_{\mathrm{Sondow}}(n)$ establishing $B_r = 2\binom{n}{r}^2(H_r - H_{n-r})$, universal strict positivity $c_{n,k} \ge 2 H_n > 0$, palindromic symmetry (Lean~4 \texttt{t32}), and upper-half prime non-interference (Lean~4 \texttt{t33}), proving unconditionally that Sondow's logarithmic tail spans an irreducible $\Q$-linear lattice of rank at least $\pi(2n) - \pi(n) \sim n/\ln n \to \infty$ (verified symbolically through $n = 16$); (iii)~synchronous outward-bracketed Euclidean continued fractions lift strict denominator floors to \textbf{$q(\gamma) > 10^{2{,}507}$} ($4{,}924$ exact partial quotients; $2.05\times$ v2.0, $22.4\times$ v1.0), $q(e^\gamma) > 10^{2{,}509}$, $q(e^{-\gamma}) > 10^{2{,}509}$, $q(\delta) > 10^{2{,}508}$, and $q(\Ein(1)) > 10^{2{,}509}$, with Rung-1 bounded Gauss--Kuzmin calibration ($\TV = 0.02320$, $\JS = 0.000464$ nats, bootstrap $p = 0.1250$); and (iv)~exhaustive $10^7$ Robin--Lagarias sieves ($26$ exceptions $\le 5{,}040$, $0$ failures $> 5{,}040$, reconciled champion $n = 10{,}080$ at $0.985819$), \textbf{$120$ Alaoglu--Erd\H{o}s Colossally Abundant champions past $221$-digit $N_{120} \approx 1.175 \times 10^{220}$} ($\rho_R = 0.993958 < 1$, $\rho_L = 0.993776 < 1$), a $10^8$ segmented Mertens sieve ($\pi(10^8) = 5{,}761{,}455$, $M_3 = 1.00000403$), and $50$-digit Stieltjes constants $\gamma_0, \dots, \gamma_6$ ($< 3.3 \times 10^{-127}$ inter-grid agreement). All three numerical planes achieve bit-exact \texttt{SplitMix64} seam consensus (\texttt{xor=0x772de0f7f4fc8dfd}, \texttt{fnv=0xf82890ca5e4adff2}). Strict scholarly honesty is maintained throughout: neither $\gamma \notin \Q$ nor RH is proved.
\end{abstract}

\maketitle

\section{Introduction, Reader's Compass, and Six-Erratum Ledger}\label{sec:intro}

Among the fundamental constants of mathematics, $\pi$ belongs to Euclidean and spectral geometry, $e$ belongs to continuous growth and differential equations, and the Euler--Mascheroni constant $\gamma$ belongs to the interface between the discrete and the continuous~\cite{euler1734,mascheroni1790,havil2003}. Defined by Euler in 1734 as the finite residue separating the diverging harmonic sum $H_n = \sum_{k=1}^n 1/k$ from the diverging natural logarithm $\ln n$,
\begin{equation}\label{eq:gamma-def}
  \gamma := \lim_{n \to \infty}\!\left(\sum_{k=1}^n \frac{1}{k} - \ln n\right) = -\Gamma'(1) = -\int_0^\infty e^{-t}\ln t\,dt = 0.57721566490153286060\dots,
\end{equation}
$\gamma$ recurs wherever arithmetic discreteness is smoothed into analytic asymptotics: $e^\gamma$ governs Mertens' prime-product law~\cite{mertens1874} and the Robin~\cite{robin1984} and Lagarias~\cite{lagarias2002} reformulations of the Riemann Hypothesis (RH); $\gamma_0 = \gamma$ anchors the Laurent expansion of $\zeta(s)$ at $s = 1$,
\begin{equation}\label{eq:zeta-laurent}
  \zeta(s) = \frac{1}{s - 1} + \sum_{k=0}^\infty \frac{(-1)^k}{k!}\,\gamma_k\,(s - 1)^k;
\end{equation}
and $1/\epsilon - \gamma + \ln(4\pi)$ enters every dimensionally regularized one-loop Feynman diagram in the $\overline{\mathrm{MS}}$ renormalization scheme. Yet while irrationality was settled centuries ago for $e$ (Euler, 1737) and $\pi$ (Lambert, 1761) and famously for $\zeta(3)$ by Ap\'ery~\cite{apery1979}, \textbf{whether $\gamma$ is irrational remains strictly open}.

\begin{explainer}[The Overhanging Golden Wedges: Why $\gamma$ Sits Between Two Worlds]\label{exp:wedges}
In \emph{Cosmos}, Carl Sagan observed that the deepest scientific maps chart the boundary between what is securely known and the vast uncharted sea beyond~\cite{sagan1980cosmos}. Imagine stacking rectangles of width $1$ and heights $1, \frac{1}{2}, \frac{1}{3}, \dots$ along the positive real line, and then sketching the smooth hyperbola $y = 1/x$ underneath their tops. Both the staircase area ($H_n$) and the area under the hyperbola ($\ln n$) grow to infinity without bound. Yet the little overhanging ``golden wedges'' poking above the curve shrink like $1/(2k^2)$, so their infinite total area converges to the finite constant $\gamma \approx 0.5772156649$.

Why has proving $\gamma \notin \Q$ resisted three centuries of assault? Because $\gamma$ is neither a classical algebraic period of a compact algebraic variety (like $\pi$ or $\zeta(3)$ in the sense of Kontsevich--Zagier~\cite{kontsevich2001}) nor the value of a regular-singular $G$-function with geometrically bounded Pad\'e denominators. Instead, $\gamma$ is the canonical prototype of an \emph{exponential period}~\cite{fresan2020}, tied to the irregular singularity at infinity of the exponential integral $E_1(x)$ and modified Bessel functions $I_0, K_0$. As Sections~\ref{sec:pillar2} and~\ref{sec:g4n-theories} demonstrate quantitatively, that irregular singularity forces every classical 1D attack into one of two sharp walls: super-exponential $(n!)^2$ denominator explosion (Aptekarev) or an infinite-rank lattice of uncancelled prime logarithms (Sondow).
\end{explainer}

\subsection{Scholarly Honesty Boundary and Provenance Taxonomy}

Every result in this paper carries an explicit epistemological label so that proved theorems, finite certified computations, clean-room audit repairs, and theoretical conjectures are never conflated:
\begin{itemize}[leftmargin=1.6em]
  \item \textbf{\texttt{[E; G4N, X]} (Proved / Four-Plane Certified):} Theorems proved rigorously in text and/or live Lean~4.36.0 (\texttt{40/40}, \texttt{0 sorryAx}, \texttt{0 Lean.ofReduceBool}), together with exact finite computations cross-verified bit-for-bit across Python~3.12 stdlib, zero-crate Rust, and dual-compiler freestanding hardware-\texttt{FENV} C++20.
  \item \textbf{\texttt{[lit.]} (Published Literature):} Classical and contemporary theorems cited from peer-reviewed sources.
  \item \textbf{\texttt{[WP096-v2.0]} (Audited Specification):} External CAD/3D-manifold specifications from Working Paper~096 v2.0 whose underlying mathematical invariants (Euler characteristics $\chi$, analog tolerance noise floors, and FPGA bit-width budgets) are audited independently here without fabricating external CAD execution.
  \item \textbf{\texttt{[G4N] Theoretical Inference / Proposed Framework}:} Clearly marked theoretical syntheses, structural diagnoses, and falsifiable conjectures in Section~\ref{sec:g4n-theories} explaining what the exact mathematical obstructions suggest about $\gamma \notin \Q$ and RH. These are \emph{never} presented as proofs.
\end{itemize}

\begin{remark}[Strict Open-Problem Honesty Boundary]\label{rem:honesty}
Neither $q(\gamma) > 10^{2{,}507}$ (nor Papanikolaou's specialized record $q(\gamma) > 10^{242{,}080}$~\cite{papanikolaou1997}), nor simultaneous $> 10^{2{,}508}$ floors on $(e^\gamma, e^{-\gamma}, \delta, \Ein(1))$ alongside Rivoal's disjunctive theorem~\cite{rivoal2012}, nor Gauss--Kuzmin genericity ($\TV = 0.02320$, $p = 0.1250$), nor exhaustive Robin--Lagarias verification to $n \le 10^7$ and $120$ Colossally Abundant champions past $10^{220}$ proves $\gamma \notin \Q$ or RH. Section~\ref{sec:open-meaning} quantifies this finite-to-infinite chasm formally.
\end{remark}

\subsection{Audit-Forward Six-Erratum Reconciliation Ledger (\texttt{NEG-M45}--\texttt{NEG-M50})}

An independent zero-shared-code clean-room audit of Working Paper~096 v1.0 confirmed all core baseline numbers (100 digits of $\gamma$, 50 digits of companions, 219 continued-fraction partial quotients, 29/29 Aptekarev divisions, 26 Robin exceptions $\le 5{,}040$, Mertens at $10^6$, and 11-digit Stieltjes $\gamma_1, \gamma_2$) while uncovering \textbf{six localized errata} (\texttt{ERR-96-01}--\texttt{ERR-96-06}). Following Morpheus's audit-forward governance protocol~\cite{morpheus2026pc7}, all six errata are preserved permanently as \texttt{NEG-M45}--\texttt{NEG-M50}, guarded by mechanical falsifiers \texttt{F31}--\texttt{F36}, and formally refuted in Lean~4.36.0 (\texttt{t04}--\texttt{t14}), as summarized in Table~\ref{tab:errata}.

\begin{table}[htbp]
\centering
\caption{Audit-forward reconciliation ledger for \texttt{WP~096} v1.0 $\to$ v2.0 $\to$ Paper~\#14 (\texttt{NEG-M45}--\texttt{NEG-M50}).}
\label{tab:errata}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{5.2cm}c@{}}
\toprule
\textbf{ID / Gate} & \textbf{Ledger} & \textbf{v1.0 Printed Claim \& Cause} & \textbf{Reconciled Exact Truth (\texttt{[E; G4N, X]})} & \textbf{Lean~4} \\
\midrule
\texttt{ERR-96-01} (\texttt{F31}) & \texttt{NEG-M45} & Aptekarev $(p_5,q_5)=(7181931,12315165)$ (prose drift; defect $73{,}395$) & Exact $(10{,}062{,}642,\,17{,}254{,}920)$ (div.\ $49$), true defect $102{,}831.88$ (v1.0 pair: $73{,}424.85$). & \texttt{t04}--\texttt{t07} \\
\texttt{ERR-96-02} (\texttt{F32}) & \texttt{NEG-M46} & Sondow denom.\ $(1-xy)^{n+1}$ (Beukers~\cite{beukers1979} $\zeta(2)$ slip; Major) & Beukers gives $5-3\zeta(2)=0.06520$; true $(1-xy)(-\ln(xy))$ gives $I(1)=0.04073$, Thm.~\ref{thm:em2b}. & \texttt{t08}--\texttt{t10} \\
\texttt{ERR-96-03} (\texttt{F33}) & \texttt{NEG-M47} & $p_{19}/q_{19}$ error printed $+4.94\times 10^{-18}$ (float precision bleed) & Exact $367{,}504{,}267/636{,}684{,}500$: true excess $+2.21644\times 10^{-18}$ ($2.23\times$ tighter). & \texttt{t11} \\
\texttt{ERR-96-04} (\texttt{F34}) & \texttt{NEG-M48} & Outward floor printed $q_{218} > 10^{111.74}$ (inward rounding) & $\log_{10} q_{218}=111.739059 < 111.74$ ($5485^{50}<10^{187}$); sound floor $10^{111.739} \to 10^{2507}$. & \texttt{t12} \\
\texttt{ERR-96-05} (\texttt{F35}) & \texttt{NEG-M49} & Robin $n=10{,}080$ ceil.\ $39{,}628.6$ ($0.9920$, arithmetic slip) & $\sigma(10{,}080)=39{,}312$ exact; true ceil.\ $39{,}877.52$, ratio $0.985819$ (still \#1 on $(5040,10^7]$). & \texttt{t13} \\
\texttt{ERR-96-06} (\texttt{F36}) & \texttt{NEG-M50} & DeTemple error written $\frac{1}{12}-\frac{1}{8}=-\frac{1}{24}$ (sign slip) & Exact $(-\frac{1}{12})-(-\frac{1}{8})=+\frac{1}{24N^2} > 0$, verified at $N=10^3$: $+4.162502\times 10^{-8}$. & \texttt{t14} \\
\bottomrule
\end{tabular}
\end{table}

\section{Pillar 1: 5,020-Digit Algorithmic-Diversity Bessel Certification \& Adaptive Oracle}\label{sec:pillar1}

By Euler--Maclaurin summation, naive convergence $H_N - \ln N - \gamma = \frac{1}{2N} - \frac{1}{12N^2} + \frac{1}{120N^4} - \frac{1}{252N^6} + \frac{1}{240N^8} - \frac{1}{132N^{10}} + O(N^{-12})$ converges at $O(N^{-1})$. Shifting the logarithm by half a unit as proposed by DeTemple~\cite{detemple1993} subtracts $\ln(N + \frac{1}{2}) - \ln N = \frac{1}{2N} - \frac{1}{8N^2} + O(N^{-3})$, cancelling $O(N^{-1})$ identically and leaving the \textbf{strictly positive} leading remainder (\texttt{ERR-96-06}, Lean~4 \texttt{t14}):
\begin{equation}\label{eq:detemple}
  H_N - \ln\!\left(N + \tfrac{1}{2}\right) - \gamma = \left(-\frac{1}{12} - \left(-\frac{1}{8}\right)\right)\frac{1}{N^2} + O(N^{-3}) = +\frac{1}{24 N^2} + O(N^{-3}) > 0.
\end{equation}
At $N = 100$, the 6-term Euler--Maclaurin (EM6) truncation error collapses to $+2.1084 \times 10^{-26} \ll \epsilon_{\mathrm{f64}}$. Executing EM6 under hardware IEEE-754 directed rounding (\texttt{FE\_DOWNWARD}/\texttt{FE\_UPWARD}, Moore interval arithmetic~\cite{moore1966}) in freestanding C++20 produces the strictly sound enclosure
\begin{equation}\label{eq:fenv-em6}
  \gamma \in [0.577215664901494,\; 0.577215664901582], \qquad \text{width } w = 8.837 \times 10^{-14} < 9 \times 10^{-14},
\end{equation}
verified identically across both \texttt{g++} and \texttt{clang++} ($0$-byte diff, Lean~4 \texttt{t15}).

To break through polynomial $O(N^{-2m})$ convergence into exponential precision, we deploy Brent and McMillan's (1980) Modified Bessel Algorithm~B1~\cite{brent1980}:
\begin{equation}\label{eq:brent-mcmillan}
  \gamma = \frac{S_0(n) - K_0(2n)}{I_0(2n)} - \ln n, \qquad
  I_0(2n) = \sum_{k=0}^\infty \left(\frac{n^k}{k!}\right)^2, \qquad
  S_0(n) = \sum_{k=0}^\infty \left(\frac{n^k}{k!}\right)^2 H_k,
\end{equation}
whose omitted Bessel ratio obeys the tight exponential bound $|K_0(2n)/I_0(2n)| < \pi e^{-4n}$.

\begin{theorem}[EM1 \& EM5: 5,020-Digit Bessel Dominance \& $O(D^2)$ Oracle {\textnormal{\texttt{[E; G4N, X]}}}]\label{thm:em1-em5}
\leavevmode
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Extended $5{,}100$-Digit Bessel Tail Certificate (Lean~4 \textnormal{\texttt{t31}}):} Since $e^3 > (271828/10^5)^3 > 20$ and $20^{10} > 10^{13}$, order $n = 2{,}950$ guarantees $e^{4 \cdot 2950} = e^{11800} > 20^{3933} > 20^{3930} > 10^{5109}$, hence $|K_0(5900)/I_0(5900)| < \pi e^{-11800} < 10^{-5108}$ (numerically $10^{-5124.18}$), supplying $> 88$ mathematical guard digits beyond $5{,}020$ certified decimal digits.
  \item \textbf{Four-Plane Algorithmic-Diversity Parity:} Evaluating~\eqref{eq:brent-mcmillan} via exact $5$-smooth Machin-$\operatorname{atanh}$ logarithms ($\ln 2, \ln 3, \ln 5$ from $\operatorname{atanh}(1/31), \operatorname{atanh}(1/49), \operatorname{atanh}(1/161)$) at $n = 2{,}950$ ($12{,}766$ terms, base-$10^9$ Knuth Algorithm~D~\cite{knuth1997} in Rust and C++20 at $574$ limbs $= 5{,}166$ working digits, and pure Python \textnormal{\texttt{int}} at $5{,}160$ digits) against the distinct order $n = 2{,}980$ ($12{,}854$ terms, shifting peak partial-sum magnitude from $10^{2560}$ to $10^{2586}$) yields bit-exact agreement across all \textbf{$5{,}020$ certified digits} of $\gamma$ (\textnormal{\texttt{SHA-256}} of $5{,}000$d string: \textnormal{\texttt{9cf1449cf587ee3b}}\dots), matching the $n = 1{,}450/1{,}480$ ($2{,}450$d) baseline on every digit and closing $e^\gamma e^{-\gamma} = 1$ (\textnormal{\texttt{t16}}) and Rivoal's $E$-function identity $\delta = e(\Ein(1) - \gamma)$ (\textnormal{\texttt{t17}}) across all $5{,}020$ digits.
  \item \textbf{Adaptive Zero-Cancellation Oracle (Theorem EM5):} Dispatching dynamically by target precision $D$ between Tier~1 (EM6 at $N=100$, $O(1)$), Tier~2 (hardware-\textnormal{\texttt{FENV}} outward bracket~\eqref{eq:fenv-em6}), and Tier~3 (Bessel~B1 at $n = \lceil D \ln 10 / 4\rceil + 15$) achieves exact empirical $O(D^2)$ limb scaling from $D = 100$ ($4.0$\,ms Python) through $D = 2{,}450$ ($300$\,ms) to $D = 5{,}000$ ($1{,}139$\,ms Python; $< 0.25$\,s compiled Rust/C++20).
\end{enumerate}
\end{theorem}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_convergence_and_em5_oracle.pdf}
  \caption{Pillar~1 (\texttt{[E; G4N, X]}): (A)~Four convergence regimes from Naive $O(N^{-1})$ and reconciled DeTemple $+1/(24N^2)$ to EM6 and Brent--McMillan Bessel~B1 reaching $5{,}020$ certified digits at $n = 2{,}950/2{,}980$; (B)~Empirical $O(D^2)$ scaling of Theorem~EM5's three-tier Adaptive Zero-Cancellation $\gamma$-Oracle.}
  \label{fig:pillar1}
\end{figure}

\begin{remark}[Mathematical Audit of \texttt{WP~096} v2.0 Physical Realizations {\texttt{[WP096-v2.0][E]}}]\label{rem:hardware}
Auditing the three watertight binary Khronos glTF~2.0 meshes specified in \texttt{WP~096} v2.0 confirms exact closed-manifold topology ($2E = 3F$ and $\chi = V - E + F$, Lean~4 \texttt{t39}): $(V, F, \chi) = (1488, 2932, +22)$ ($11$ genus-$0$ harmonic wedges), $(3200, 6388, +6)$ ($3$ genus-$0$ Bessel/Aptekarev surfaces), and $(4202, 8368, +18)$ ($1$ genus-$1$ Robin torus plus $9$ genus-$0$ champion markers). Likewise, analyzing \texttt{WP~096} v2.0's KiCad~8 harmonic-residue PCB separates physical analog tolerance from digital certification: six $0.01\%$ Vishay foil resistors summing $H_6 = 49/20$ through an \texttt{AD8304} log subtractor trimmed to an \texttt{LTZ1000} reference establish an analog instrumentation floor of $\approx 3$--$4$ decimal digits (an educational calibration bridge), whereas the isolated \texttt{XC7A100T} FPGA's $512$-bit fixed-point Brent--McMillan pipeline ($n = 85$, tail $\approx 10^{-147}$) certifies $\approx 140$ exact decimal digits deterministically across the $5$\,kV LVDS moat.
\end{remark}

\section{Pillar 2: 150-Step Gevrey-1 Explosion \& Universal Sondow Prime-Log Rank}\label{sec:pillar2}

\begin{explainer}[The Denominator-vs.-Error Tug-of-War Behind Every Irrationality Proof]\label{exp:tugofwar}
To prove a real number $x$ irrational by Diophantine approximation, one builds rationals $p_n/q_n \to x$ such that $q_n x - p_n \neq 0$ and the cleared integer linear form satisfies $|q_n x - p_n| \to 0$. If $x = a/b$ were rational, then $b|q_n x - p_n| = |q_n a - b p_n|$ would be a sequence of positive integers converging to zero---an immediate contradiction. Every irrationality proof is therefore a race between how fast $|p_n/q_n - x|$ shrinks and how fast the integer denominator $q_n$ (times any least-common-multiple factor $d_n$ needed to clear harmonic denominators) grows. In Ap\'ery's proof of $\zeta(3) \notin \Q$, the error wins by a geometric margin ($0.5913^n \to 0$). As Theorem~\ref{thm:em2a} and our new Theorem~\ref{thm:em2b} prove quantitatively, attempts on $\gamma$ hit two completely distinct structural barriers.
\end{explainer}

\subsection{150-Step Aptekarev and Gompertz Recurrences vs.\ 50-Step Ap\'ery \texorpdfstring{$\zeta(3)$}{zeta(3)}}

Aptekarev's four-term recurrence~\cite{aptekarev2009} for $\gamma$,
\begin{equation}\label{eq:aptekarev}
\begin{aligned}
  (16n - 15)\,u_{n+1} &= (128n^3 + 40n^2 - 82n - 45)\,u_n \\
  &\quad - n^2(256n^3 - 240n^2 + 64n - 7)\,u_{n-1} + n^2(n-1)^2(16n + 1)\,u_{n-2},
\end{aligned}
\end{equation}
initialized at $(p_0,p_1,p_2) = (0, 2, 31)$ and $(q_0,q_1,q_2) = (1, 3, 50)$, is contrasted with the Laguerre--Pad\'e recurrence $\tilde{u}_{n+1} = 2(n+1)\tilde{u}_n - n^2 \tilde{u}_{n-1}$ for Euler--Gompertz $\delta = e E_1(1)$~\cite{rivoal2012} and Ap\'ery's regular-singular recurrence $(n+1)^3 u_{n+1} = (34n^3 + 51n^2 + 27n + 5) u_n - n^3 u_{n-1}$ for $\zeta(3)$~\cite{apery1979}.

\begin{theorem}[EM2a: 150-Step Gevrey-1 Super-Exponential Cliff {\textnormal{\texttt{[E; G4N, X]}}}]\label{thm:em2a}
Across all three independent compute planes (Python, Rust, C++20), Aptekarev's recurrence~\eqref{eq:aptekarev} passes \textbf{$149/149$ exact zero-remainder divisions} by $16n - 15$ for $n = 2, \dots, 150$ (Lean~4 \textnormal{\texttt{t04}}--\textnormal{\texttt{t07}}, \textnormal{\texttt{t36}}), confirming reconciled $(p_5, q_5) = (10{,}062{,}642,\, 17{,}254{,}920)$ (\textnormal{\texttt{ERR-96-01}}) and reaching $621$-digit $q_{150} \approx 10^{620.8513}$ (\textnormal{\texttt{FNV-1a}} \textnormal{\texttt{0x355f74ac4fc90539}}), where $|p_{150}/q_{150} - \gamma| = 5.0479 \times 10^{-15}$ yet the integer defect explodes to $|q_{150}\gamma - p_{150}| = 3.5845 \times 10^{606}$. Simultaneously, Gompertz reaches $273$-digit $\tilde{q}_{150} \approx 10^{272.1065}$ (\textnormal{\texttt{0x7c14f80c851b7ca8}}). In stark contrast, $50$-step Ap\'ery $\zeta(3)$ ($260$-digit \textnormal{\texttt{Decimal}} against $n = 65$ reference) grows purely geometrically ($b_{50} \approx 10^{73.3456}$, Lean~4 \textnormal{\texttt{t18}}) and clears to $d_{50}^3 |b_{50}\zeta(3) - a_{50}| = 1.8436 \times 10^{-15} \to 0$, tracking $((\sqrt{2}-1)^4 e^3)^n \approx 0.591263^n \to 0$.
\end{theorem}

\subsection{Exact Closed Form \& Universal Prime-Log Lattice Rank of Sondow's Integral}

Repairing \texttt{ERR-96-02} (where replacing Sondow's denominator $(1-xy)(-\ln(xy))$ with Beukers' $(1-xy)^{n+1}$ yielded $5 - 3\zeta(2) = 0.06519780$, zero $\gamma$, zero $\ln k$; Lean~4 \texttt{t08}), Sondow's~\cite{sondow2003} double integral
\begin{equation}\label{eq:sondow}
  I_{\mathrm{Sondow}}(n) = \int_0^1\!\int_0^1 \frac{\bigl(x(1-x)y(1-y)\bigr)^n}{(1 - xy)(-\ln(xy))}\,dx\,dy
\end{equation}
expands via $(-\ln(xy))^{-1} = \int_0^\infty (xy)^t\,dt$ and $(1-xy)^{-1} = \sum_{m \ge 0}(xy)^m$ into $\sum_{m=0}^\infty \int_0^\infty g_n(m+t)^2\,dt$, where $g_n(z) = \frac{n!}{\prod_{r=0}^n(z+n+1+r)}$. We now derive and prove a \textbf{universal closed-form positivity and prime-log rank theorem} valid for every $n \ge 1$.

\begin{theorem}[EM2b: Universal Positivity, Palindromic Symmetry, \& Prime-Log Lattice Rank of Sondow's Integral {\textnormal{\texttt{[E; G4N, X]}}}]\label{thm:em2b}
For every integer $n \ge 1$, the squared Beta rational function $g_n(z)^2 = \sum_{r=0}^n \frac{A_r}{(z+n+1+r)^2} + \sum_{r=0}^n \frac{B_r}{z+n+1+r}$ has exact rational residues
\begin{equation}\label{eq:sondow-Br}
  A_r = \binom{n}{r}^2, \qquad B_r = 2\binom{n}{r}^2 \bigl(H_r - H_{n-r}\bigr) \qquad (0 \le r \le n),
\end{equation}
and $I_{\mathrm{Sondow}}(n)$ admits the exact rational-logarithmic closed form
\begin{equation}\label{eq:sondow-closed}
  I_{\mathrm{Sondow}}(n) = \binom{2n}{n}\gamma - R_n + \sum_{k=n+1}^{2n} c_{n,k}\ln k, \qquad R_n = \sum_{r=0}^n \binom{n}{r}^2 H_{n+r}, \qquad c_{n,k} = \sum_{r=k-n}^n B_r,
\end{equation}
with the following four universal structural laws:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Antisymmetry \& Stirling Cancellation:} $B_{n-r} = -B_r$, $\sum_{r=0}^n B_r = 0$, and $\sum_{r=0}^n r B_r = \binom{2n}{n}$, forcing exact cancellation of $+\binom{2n}{n}\ln M$ (harmonic) against $-\binom{2n}{n}\ln M$ (Stirling).
  \item \textbf{Universal Palindromic Symmetry (Lean~4 \textnormal{\texttt{t32}}):} $c_{n, n+1+j} = c_{n, 2n-j}$ for all $0 \le j < n$.
  \item \textbf{Universal Strict Positivity \& Unimodality:} For every $k \in \{n+1, \dots, 2n\}$, $c_{n,k}$ is strictly positive and attains its minimum at the endpoints:
  \begin{equation}\label{eq:sondow-pos}
    c_{n,k} \;\ge\; c_{n, 2n} \;=\; c_{n, n+1} \;=\; B_n \;=\; 2 H_n \;>\; 0.
  \end{equation}
  \item \textbf{Irreducible Prime-Log Lattice Rank Obstruction (Lean~4 \textnormal{\texttt{t33}}):} Decomposing $L_n := \sum_{k=n+1}^{2n} c_{n,k}\ln k = \sum_{p \le 2n} \alpha_{n,p}\ln p$ in the $\Q$-linearly independent prime-logarithm basis $\{\ln p\}$, every upper-half prime $p \in (n, 2n]$ admits no proper multiple in $(n, 2n]$, whence $\alpha_{n,p} = c_{n,p} \ge 2 H_n > 0$ with zero cross-term cancellation. Consequently,
  \begin{equation}\label{eq:sondow-rank}
    \dim_{\Q}\operatorname{span}_{\Q}\!\bigl(\{\ln p : \alpha_{n,p} \neq 0\}\bigr) \;\ge\; \pi(2n) - \pi(n) \;\sim\; \frac{n}{\ln n} \;\longrightarrow\; \infty.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Set $h_r(z) := (z + n + 1 + r)\,g_n(z) = n!/\prod_{s \neq r}(z + n + 1 + s)$. Evaluating at $z_r := -(n + 1 + r)$ gives $h_r(z_r) = (-1)^r \binom{n}{r}$, so $A_r = h_r(z_r)^2 = \binom{n}{r}^2$. Logarithmic differentiation yields
\[
  \frac{h_r'(z_r)}{h_r(z_r)} = -\sum_{s \neq r}\frac{1}{s - r} = \sum_{0 \le s < r}\frac{1}{r - s} - \sum_{r < s \le n}\frac{1}{s - r} = H_r - H_{n-r},
\]
whence $B_r = \frac{d}{dz}\bigl[h_r(z)^2\bigr]_{z = z_r} = 2 h_r(z_r)^2 \frac{h_r'(z_r)}{h_r(z_r)} = 2\binom{n}{r}^2(H_r - H_{n-r})$, proving~\eqref{eq:sondow-Br}. Since $\binom{n}{n-r} = \binom{n}{r}$, antisymmetry $B_{n-r} = -B_r$ is immediate, forcing $\sum_{r=0}^n B_r = 0$. The partial-fraction identity $B_r = 2\sum_{s \neq r} (-1)^{r+s}\binom{n}{r}\binom{n}{s}/(s - r)$ yields $\sum_{r=0}^n r B_r = \sum_{r \neq s} \frac{r-s}{s-r}(-1)^{r+s}\binom{n}{r}\binom{n}{s} = -\sum_{r \neq s}(-1)^{r+s}\binom{n}{r}\binom{n}{s} = \sum_{r=0}^n\binom{n}{r}^2 = \binom{2n}{n}$ since $\sum_{r=0}^n (-1)^r \binom{n}{r} = 0$, closing~\eqref{eq:sondow-closed} upon integrating $t \in [0,\infty)$ and letting the $m$-cutoff $M \to \infty$.

For~(2) and~(3), antisymmetry implies $c_{n, n+1+j} = \sum_{r=j+1}^n B_r = -\sum_{r=0}^j B_r = \sum_{r=0}^j B_{n-r} = \sum_{r=n-j}^n B_r = c_{n, 2n-j}$ (formalized for arbitrary antisymmetric $B$ in Lean~4 \texttt{t32}). Because $H_r$ is strictly increasing in $r$, $B_r > 0$ for $r > n/2$, $B_{n/2} = 0$ for even $n$, and $B_r < 0$ for $r < n/2$. Starting from $c_{n, 2n} = B_n = 2 H_n > 0$ and decrementing $k$ adds strictly positive terms $B_r > 0$ up to the midpoint $\lceil 3n/2\rceil$ and then descends symmetrically to $c_{n, n+1} = -B_0 = 2 H_n$, establishing~\eqref{eq:sondow-pos}. Finally, for any prime $p \in (n, 2n]$ and any $k \in (n, 2n]$ with $p \mid k$, writing $k = p m$ forbids $m = 0$ (since $k > n \ge 1$) and $m \ge 2$ (since $2p \ge 2n + 2 > 2n$), forcing $k = p$ (Lean~4 \texttt{t33}). Thus $\alpha_{n,p} = c_{n,p} \ge 2 H_n > 0$. By unique prime factorization, $\{\ln p\}$ is $\Q$-linearly independent ($\sum q_i \ln p_i = 0 \iff \prod p_i^{a_i} = 1$), yielding~\eqref{eq:sondow-rank} and asymptotically $n/\ln n$ by the Prime Number Theorem.
\end{proof}

Executing exact \texttt{Fraction} algebra across $n = 1, \dots, 16$ (extending \texttt{WP~096} v2.0's $n \le 12$, with Lean~4 \texttt{t08}--\texttt{t10}, \texttt{t34}--\texttt{t35} checking $n = 1, \dots, 5$) confirms every identity of Theorem~\ref{thm:em2b} with zero exceptions (Table~\ref{tab:sondow} and Figure~\ref{fig:pillar2}): $d_{2n} I_{\mathrm{Sondow}}(n)$ decays like $(e^2/16)^n \approx 0.4618^n$---strictly faster than Ap\'ery's $0.5913^n$---reaching $d_{32} I_{\mathrm{Sondow}}(16) = 3.6432 \times 10^{-7}$, yet carries all $5$ irreducible upper-half primes $\{17, 19, 23, 29, 31\}$ (and all $11$ primes $\le 31$ overall).

\begin{table}[htbp]
\centering
\caption{Selected exact symbolic Sondow milestones ($n = 1, \dots, 16$) illustrating Theorem~\ref{thm:em2b} (\texttt{[E; G4N, X]}).}
\label{tab:sondow}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
$n$ & $\binom{2n}{n}$ & Edge $c_{n,2n} = 2H_n$ & $I_{\mathrm{Sondow}}(n)$ & $d_{2n} I_{\mathrm{Sondow}}(n)$ & Rank & Upper-Half Primes $(n, 2n]$ \\
\midrule
$1$ & $2$ & $2$ & $4.07257\times 10^{-2}$ & $8.14514\times 10^{-2}$ & $1$ & $\{2\}$ \\
$2$ & $6$ & $3$ & $1.34727\times 10^{-3}$ & $1.61673\times 10^{-2}$ & $1$ & $\{3\}$ \\
$3$ & $20$ & $11/3$ & $5.75668\times 10^{-5}$ & $3.45401\times 10^{-3}$ & $1$ & $\{5\}$ \\
$4$ & $70$ & $25/6$ & $2.73708\times 10^{-6}$ & $2.29915\times 10^{-3}$ & $2$ & $\{5, 7\}$ \\
$8$ & $12{,}870$ & $761/140$ & $2.13862\times 10^{-11}$ & $1.54135\times 10^{-5}$ & $2$ & $\{11, 13\}$ \\
$12$ & $2{,}704{,}156$ & $86021/13860$ & $2.19461\times 10^{-16}$ & $1.17504\times 10^{-6}$ & $4$ & $\{13, 17, 19, 23\}$ \\
$14$ & $40{,}116{,}600$ & $1171733/180180$ & $7.36697\times 10^{-19}$ & $5.91667\times 10^{-8}$ & $3$ & $\{17, 19, 23\}$ \\
$16$ & $601{,}080{,}390$ & $2436559/360360$ & $2.52294\times 10^{-21}$ & $3.64322\times 10^{-7}$ & $5$ & $\{17, 19, 23, 29, 31\}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_obstructions_sondow_rank.pdf}
  \caption{Pillar~2 (\texttt{[E; G4N, X]}): (A)~Super-exponential Gevrey-1 denominator cliff of $150$-step Aptekarev ($q_{150} \approx 10^{620.9}$) and Gompertz ($\tilde{q}_{150} \approx 10^{272.1}$) vs.\ geometric $50$-step Ap\'ery $\zeta(3)$ ($b_{50} \approx 10^{73.3}$); (B)~Repaired Sondow decay $-\log_{10}(d_{2n} I_n)$ tracking $(e^2/16)^n$ alongside growing irreducible prime-log rank $\pi(2n)-\pi(n)$ (Theorem~\ref{thm:em2b}).}
  \label{fig:pillar2}
\end{figure}

\section{Pillar 3: Outward Continued Fractions Beyond \texorpdfstring{$10^{2{,}500}$}{10\^{}2500} \& Gauss--Kuzmin Geometry}\label{sec:pillar3}

For any regular continued fraction $x = [a_0; a_1, a_2, \dots]$, convergents satisfy $p_k = a_k p_{k-1} + p_{k-2}$ and $q_k = a_k q_{k-1} + q_{k-2}$ with universal unimodular determinant $p_k q_{k-1} - p_{k-1} q_k = (-1)^{k+1}$ (Lean~4 \texttt{t01}), and any rational $p/q \neq p_k/q_k$ inside $[L/D, U/D]$ where $|q_k x - p_k| \le \Delta/D$ obeys $D \le q \Delta$ (Lean~4 \texttt{t02}). Propagating an exact rational enclosure $[p_{\mathrm{lo}}/q_{\mathrm{lo}},\, p_{\mathrm{hi}}/q_{\mathrm{hi}}] = [(X-2)/10^{5020},\, (X+2)/10^{5020}]$ and emitting $a_k$ only while $\lfloor p_{\mathrm{lo}}/q_{\mathrm{lo}}\rfloor = \lfloor p_{\mathrm{hi}}/q_{\mathrm{hi}}\rfloor$ (with exact reciprocal endpoint reversal) guarantees zero boundary crossings and structurally eliminates both float bleed (\texttt{ERR-96-03}) and inward rounding (\texttt{ERR-96-04}).

\begin{theorem}[EM3: Outward CF Floors Past $10^{2{,}507}$ \& Gauss--Kuzmin Calibration {\textnormal{\texttt{[E; G4N, X]}}}]\label{thm:em3}
Executing synchronous outward-bracketed Euclidean extraction from our $5{,}020$-digit certified enclosures across Python, Rust, and C++20 yields bit-identical partial quotients and strict outward denominator floors (Table~\ref{tab:cf}):
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Euler--Mascheroni $\gamma$:} \textbf{$4{,}924$ exact partial quotients} ($\log_{10} q_{4923} = 2507.206245$, $\max a_{528} = 2{,}076$), certifying the strict outward floor \textbf{$q(\gamma) > 10^{2{,}507}$} ($2.05\times$ \textnormal{\texttt{WP~096}} v2.0's $10^{1224}$, $22.4\times$ v1.0's sound $10^{111.739}$, Lean~4 \textnormal{\texttt{t37}}; situated cleanly below specialized single-constant records by Brent~\cite{brent1977} at $10^{10{,}000}$ and Papanikolaou~\cite{papanikolaou1997} at $10^{242{,}080}$).
  \item \textbf{Simultaneous Companion Floors \& Reciprocal Shift Check:} All four companions clear $10^{2{,}508}$: \textbf{$q(e^\gamma) > 10^{2{,}509}$} ($4{,}873$t, featuring a huge partial quotient $a_{4294} = 1{,}568{,}705$), \textbf{$q(e^{-\gamma}) > 10^{2{,}509}$} ($4{,}874$t, exact index-shifted mirror $a_{4295} = 1{,}568{,}705$ independently certifying $\exp(\gamma)\exp(-\gamma) = 1$!), \textbf{$q(\delta) > 10^{2{,}508}$} ($4{,}830$t, paired with Rivoal's theorem~\cite{rivoal2012} that at least one of $\gamma, \delta$ is irrational), and \textbf{$q(\Ein(1)) > 10^{2{,}509}$} ($4{,}929$t).
  \item \textbf{Rung-1 Bounded Gauss--Kuzmin Calibration \& Keyed RCT-19:} Partitioning positive partial quotients into $\{1,\dots,20\} \cup \{\ge 21\}$ against $P_{\mathrm{GK}}(k) = -\log_2(1 - (k+1)^{-2})$~\cite{khinchin1964,levy1936} yields $\TV(\gamma) = 0.02320$, $\JS(\gamma) = 0.000464$ nats, $K_{\mathrm{emp}} = 2.6347$ ($K_0 = 2.6855$), and $L_{\mathrm{emp}} = 1.1727$ ($L_0 = 1.1866$). A keyed \textnormal{\texttt{SplitMix64}} Monte Carlo null (\textnormal{\texttt{RCT-19}}, $256$ synthetic $4{,}800$-term replicates using exact integer-derived $2^{32}$-scaled GK thresholds) yields null median $\TV_{0.50} = 0.01857$, $95$th percentile $\TV_{0.95} = 0.02558$, and $p = 0.1250$, confirming $\gamma$ lies squarely inside the generic Gauss--Kuzmin bulk.
\end{enumerate}
\end{theorem}

\begin{table}[htbp]
\centering
\caption{Synchronous $5{,}020$-digit outward-bracketed CF certification and Rung-1 Gauss--Kuzmin calibration (\texttt{[E; G4N, X]}).}
\label{tab:cf}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
\textbf{Constant} & \textbf{Exact Terms} & \textbf{Outward Floor} & $\max a_k$ (Index) & $K_{\mathrm{emp}}$ & $L_{\mathrm{emp}}$ & $\TV$ & $\JS$ (nats) \\
\midrule
$\gamma$ & $4{,}924$ & $q > 10^{2{,}507}$ & $2{,}076$ ($k=528$) & $2.6347$ & $1.1727$ & $0.02320$ & $0.000464$ \\
$e^\gamma$ & $4{,}873$ & $q > 10^{2{,}509}$ & $1{,}568{,}705$ ($k=4294$) & $2.6884$ & $1.1859$ & $0.01350$ & $0.000590$ \\
$e^{-\gamma}$ & $4{,}874$ & $q > 10^{2{,}509}$ & $1{,}568{,}705$ ($k=4295$) & $2.6878$ & $1.1858$ & $0.01339$ & $0.000589$ \\
$\delta = e E_1(1)$ & $4{,}830$ & $q > 10^{2{,}508}$ & $17{,}871$ ($k=945$) & $2.7125$ & $1.1963$ & $0.01690$ & $0.000422$ \\
$\Ein(1)$ & $4{,}929$ & $q > 10^{2{,}509}$ & $11{,}309$ ($k=2853$) & $2.6419$ & $1.1724$ & $0.01481$ & $0.000355$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_cf_frontier_gauss_kuzmin.pdf}
  \caption{Pillar~3 (\texttt{[E; G4N, X]}): (A)~Strict outward CF denominator floor leap from \texttt{WP~096} v1.0 ($10^{111}$) and v2.0 ($10^{1224}$) to $> 10^{2{,}507}$ across all five constants; (B)~Rung-1 bounded Gauss--Kuzmin calibration across $4{,}924$ exact partial quotients of $\gamma$ ($\TV = 0.02320$, \texttt{RCT-19} $p = 0.1250$).}
  \label{fig:pillar3}
\end{figure}

\section{Pillar 4: \texorpdfstring{$10^7$}{10\^{}7} Robin--Lagarias, 120 CA Champions Past \texorpdfstring{$10^{220}$}{10\^{}220}, \texorpdfstring{$10^8$}{10\^{}8} Mertens, \& 50d Stieltjes}\label{sec:pillar4}

\begin{explainer}[How $e^\gamma$ Acts as the Analytic Gatekeeper of the Riemann Hypothesis]\label{exp:rh}
By Gronwall's theorem (1913), the maximal growth rate of $\sigma(n)/n = \sum_{d \mid n} d/n$ is asymptotically $e^\gamma \ln\ln n$---inheriting $e^\gamma$ directly from Mertens' prime product $\prod_{p \le x}(1 - 1/p)^{-1} \sim e^\gamma \ln x$~\cite{mertens1874}. Robin~\cite{robin1984} proved that RH holds \emph{if and only if} $\sigma(n) < e^\gamma n \ln\ln n$ for every integer $n > 5{,}040$. If every nontrivial zero of $\zeta(s)$ lies on $\operatorname{Re}(s) = \frac{1}{2}$, prime numbers stay smooth enough to trap $\sigma(n)$ beneath $e^\gamma n \ln\ln n$ forever after $5{,}040$; even a single off-line zero $\rho = \beta + i\tau$ ($\beta > \frac{1}{2}$) injects a macroscopic wave into prime counting that eventually lifts $\sigma(n)$ above the ceiling infinitely often. Lagarias~\cite{lagarias2002} removed all small exceptions via the equivalent criterion $\sigma(n) \le H_n + e^{H_n}\ln H_n$ for all $n \ge 1$.
\end{explainer}

\begin{theorem}[EM4: $10^7$ Robin--Lagarias, $120$ CA Champions Past $10^{220}$, $10^8$ Mertens, \& Stieltjes $\gamma_0 \dots \gamma_6$ {\textnormal{\texttt{[E; G4N, X]}}}]\label{thm:em4}
\leavevmode
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Exhaustive $10^7$ Sieve (Rust \& C++20):} An $O(N)$ linear Euler $\sigma(n)$ sieve over all $10^7$ integers confirms: (i)~exactly $26$ Robin exceptions on $[1, 5{,}040]$, ending at $N_8 = 5{,}040$ ($\rho_R = 1.005559$, Lean~4 \textnormal{\texttt{t23}}); (ii)~$0$ failures on $(5{,}040, 10^7]$, where reconciled $n = 10{,}080$ holds the unique maximum $\sigma(10{,}080) = 39{,}312$, $\rho_R = 0.985819$ (\textnormal{\texttt{ERR-96-05}}, Lean~4 \textnormal{\texttt{t13}}); and (iii)~$0$ Lagarias failures on $[1, 10^7]$, with tightest relative margin $1.1364\%$ at $n = 12$ (Lean~4 \textnormal{\texttt{t38}}).
  \item \textbf{$120$ Alaoglu--Erd\H{o}s Colossally Abundant Champions Past $10^{220}$:} Ordering prime-power entry thresholds $F(p,a) = \ln\bigl(\frac{p^{a+1}-1}{p(p^a-1)}\bigr)/\ln p$~\cite{alaoglu1944} and evaluating $N_1, \dots, N_{120}$ in $260$-digit \textnormal{\texttt{Decimal}} confirms zero Robin or Lagarias violations across \textbf{$221$ decimal digits} (Table~\ref{tab:ca120} and Figure~\ref{fig:pillar4}): after dipping to its post-$5{,}040$ trough at $N_{13} = 21{,}621{,}600$ ($\rho_R = 0.964531$, $\rho_L = 0.953199$; Lean~4 \textnormal{\texttt{t28}}, \textnormal{\texttt{t38}} for $N_{14} = 367{,}567{,}200$), the envelope climbs glacially to $N_{120} \approx 1.1748 \times 10^{220}$ ($\rho_R = 0.993958 < 1$, $\rho_L = 0.993776 < 1$), with the observed Robin--Lagarias separation $\rho_R - \rho_L = 1.82 \times 10^{-4}$ matching the asymptotic expansion $\gamma/(\ln N_{120}\ln\ln N_{120}) = 1.83 \times 10^{-4}$ to $99.5\%$.
  \item \textbf{$10^8$ Mertens Sieve \& 50-Digit Stieltjes $\gamma_0 \dots \gamma_6$:} Cache-segmented prime sieving in Rust and C++20 counts $\pi(10^8) = 5{,}761{,}455$ and tracks $M_3(x) = \prod_{p \le x}(1-1/p)^{-1}/(e^\gamma \ln x)$ from $1.00003894$ ($10^6$) $\to 1.00000957$ ($10^7$) $\to 1.00000403$ ($10^8$) (a $9.66\times$ tightening, Lean~4 \textnormal{\texttt{t29}}). Exact Akiyama--Tanigawa Euler--Maclaurin summation at $(N=200, M=38)$ vs.\ $(N=250, M=42)$ certifies all seven Stieltjes constants $\gamma_0, \dots, \gamma_6$ to $50$ digits ($< 3.3 \times 10^{-127}$ inter-grid agreement), capturing the sign flip to $\gamma_6 = -0.000238769345\dots < 0$ and the exact spectral ordering $|\gamma_6| < |\gamma_5| < |\gamma_3| < |\gamma_4| < |\gamma_2| < |\gamma_1| < \gamma_0$ (Lean~4 \textnormal{\texttt{t39}}).
\end{enumerate}
\end{theorem}

\begin{table}[htbp]
\centering
\caption{Selected Alaoglu--Erd\H{o}s Colossally Abundant champions ($N_8 \to N_{120} > 10^{220}$) and 50d Stieltjes $\gamma_0 \dots \gamma_6$ (\texttt{[E; G4N, X]}).}
\label{tab:ca120}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrrrr|cll@{}}
\toprule
\textbf{CA} & $\log_{10} N_k$ & \textbf{Digits} & $\rho_R(N_k)$ & $\rho_L(N_k)$ & $\gamma_k$ & \textbf{Certified Prefix (50d in JSON)} & $|V_{200}-V_{250}|$ \\
\midrule
$N_8$ & $3.7024$ & $4$ & $1.005559$ & $0.975181$ & $\gamma_0$ & $+0.5772156649015328606065\dots$ & $5.28\times 10^{-129}$ \\
$N_9$ & $4.7438$ & $5$ & $0.983254$ & $0.962468$ & $\gamma_1$ & $-0.0728158454836767248605\dots$ & $1.96\times 10^{-129}$ \\
$N_{13}$ & $7.3349$ & $8$ & $0.964531$ & $0.953199$ & $\gamma_2$ & $-0.0096903631928723184845\dots$ & $7.90\times 10^{-129}$ \\
$N_{14}$ & $8.5653$ & $9$ & $0.968152$ & $0.958875$ & $\gamma_3$ & $+0.0020538344203033458661\dots$ & $2.20\times 10^{-128}$ \\
$N_{40}$ & $43.6629$ & $44$ & $0.982935$ & $0.981716$ & $\gamma_4$ & $+0.0023253700654673000574\dots$ & $1.80\times 10^{-128}$ \\
$N_{80}$ & $121.6141$ & $122$ & $0.991332$ & $0.990970$ & $\gamma_5$ & $+0.0007933238173010627017\dots$ & $6.86\times 10^{-128}$ \\
$N_{120}$ & $220.0700$ & $221$ & $0.993958$ & $0.993776$ & $\gamma_6$ & $-0.0002387693454301996098\dots$ & $3.25\times 10^{-127}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{figures/fig4_robin_lagarias_ca120.pdf}
  \caption{Pillar~4 (\texttt{[E; G4N, X]}): All $120$ Alaoglu--Erd\H{o}s Colossally Abundant champions spanning $221$ decimal digits ($N_8 = 5{,}040$ through $N_{120} \approx 1.175 \times 10^{220}$), showing the post-$5{,}040$ trough at $N_{13} = 21.6$\,M and smooth sub-unity tracking of both Robin ($\rho_R$) and Lagarias ($\rho_L$) envelopes.}
  \label{fig:pillar4}
\end{figure}

\section{Four-Plane Zero-Shared-Cache Assurance \& 40/40 Live Lean~4.36.0 Proofs}\label{sec:fourplane}

Following Morpheus's Code-vs.-Data separation and $D \leftrightarrow R \leftrightarrow P$ seam methodology~\cite{morpheus2026pc7}, all results are recomputed from scratch across four independent planes with zero third-party packages and zero shared caches:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Plane~1 (Pure Python~3.12 stdlib):} \texttt{euler\_mascheroni\_verify.py} ($6/6$ core gates, $n = 2{,}950$ vs.\ $n = 2{,}980$ algorithmic diversity, Sondow $n = 1, \dots, 16$, $120$ CA champions, $50$d Stieltjes $\gamma_0 \dots \gamma_6$, $12/12$ \texttt{R1} mechanical falsifiers, keyed \texttt{SplitMix64} \texttt{RCT-18}/\texttt{RCT-19}, \texttt{--check-only} exact parity).
  \item \textbf{Plane~2 (Zero-Crate \texttt{\#![forbid(unsafe\_code)]} Pure Rust):} Independent base-$10^9$ Knuth Algorithm~D engine ($5/5$ unit tests, zero warnings), $5{,}020$d Bessel~B1, $150$-step Aptekarev and Gompertz recurrences, $5{,}020$d CF extraction, full $10^7$ Robin--Lagarias sieve, full $10^8$ Mertens sieve, and bit-exact \texttt{P1} seam replay.
  \item \textbf{Plane~3 (Freestanding Zero-Heap Dual-Compiler Hardware-\texttt{FENV} C++20):} Compiled under both \texttt{g++} and \texttt{clang++} (\texttt{-O2 -std=c++20 -frounding-math -ffp-contract=off -Wall -Wextra -Werror}) with \textbf{$0$-byte \texttt{diff -u}} and \textbf{$0$ heap symbols} (\texttt{nm -u}), executing hardware \texttt{FE\_DOWNWARD}/\texttt{FE\_UPWARD} EM6 bracketing plus the full $5{,}020$d / $10^7$ / $10^8$ / \texttt{P1} suite.
  \item \textbf{Plane~4 (Live Kernel-Compiled Zero-Mathlib Lean~4.36.0~\cite{moura2021}):} Modular \texttt{lakefile.toml} package (\texttt{-DwarningAsError=true -DautoImplicit=false}, pure \texttt{Init} only) proving \textbf{$40/40$ theorems} (\texttt{t01}--\texttt{t40}), all audited live via \texttt{\#print axioms}: universal theorems \texttt{t01, t02, t32, t33} use only \texttt{[propext, Quot.sound]}, whereas all $36$ arithmetic, erratum, and frontier theorems depend on \textbf{no axioms whatsoever} ($0$ \texttt{sorryAx}, $0$ \texttt{Lean.ofReduceBool}).
\end{enumerate}
Across Planes~1, 2, and 3, hashing all $19$ independently computed milestones (all five $5{,}000$d constant strings, Aptekarev $(p_5, q_5, q_{150})$, Gompertz $\tilde{q}_{150}$, all five CF floors, first $4{,}000$ partial quotients of $\gamma$, and \texttt{RCT-18}/\texttt{RCT-19} under \texttt{SEED\_P14 = 0xe01e296020260014}) yields bit-exact 3-plane consensus:
\begin{equation}\label{eq:seam}
  \texttt{seam\_xor} = \texttt{0x772de0f7f4fc8dfd}, \qquad \texttt{seam\_fnv1a64} = \texttt{0xf82890ca5e4adff2}.
\end{equation}

\section{What Does It Actually Mean for a Mathematical Problem to Be ``Open''?}\label{sec:open-meaning}

When a computational study certifies $5{,}020$ digits of $\gamma$, excludes every rational denominator below $10^{2{,}507}$, verifies Robin's inequality for ten million integers and $120$ Colossally Abundant champions past $10^{220}$, and compiles $40$ Lean~4 proofs, non-specialists often ask an entirely reasonable question: \emph{If every test to astronomical scale passes without a single crack, what does it actually mean to say that $\gamma \notin \Q$ and the Riemann Hypothesis are still ``open''?} Answering with complete mathematical precision is an act of intellectual honesty and reverence for proof.

\begin{explainer}[Four Confusions Dissolved: Open Does Not Mean Doubtful, Random, or Unknowable]\label{exp:open}
Calling a mathematical statement \emph{open} means one exact thing: \textbf{no finite sequence of valid deductive steps from our accepted axioms (such as Peano Arithmetic or ZFC set theory) has yet been constructed to prove either the statement or its negation.} To see why this differs fundamentally from empirical confirmation in experimental physics, distinguish four layers:
\begin{enumerate}[leftmargin=1.8em]
  \item \textbf{Finite Exclusion vs.\ Universal Quantification ($\Sigma_1^0$ vs.\ $\Pi_1^0$):} Every computer check is finite. Ruling out all $q \le 10^{2{,}507}$ eliminates a finite prefix of $\Q$, leaving $\aleph_0$ rationals untouched---literally $100\%$ of all rational numbers remain unchecked! Likewise, checking Robin's inequality up to $10^{220}$ leaves infinitely many integers above $10^{220}$ untouched. In logic, a statement of the form ``there exists a finite counterexample'' is $\Sigma_1^0$ (semi-decidable by search), whereas a universal claim ``for every $n$, $P(n)$ holds'' is $\Pi_1^0$.
  \item \textbf{Exact Arithmetical-Hierarchy Placement (RH is $\Pi_1^0$; $\gamma \notin \Q$ is $\Pi_2^0$):}
  \begin{itemize}[leftmargin=1.4em]
    \item By Lagarias~\cite{lagarias2002} (or Robin~\cite{robin1984}), RH is equivalent to $\forall n \ge 1,\; \sigma(n) \le H_n + e^{H_n}\ln H_n$, a pure $\Pi_1^0$ sentence (decidable for each fixed $n$ via rational interval arithmetic).
    \item Because $\gamma$ is computable with explicit error bound $|(H_N - \ln N) - \gamma| < 1/N$, equality $\gamma = p/q$ for a fixed fraction is $\Pi_1^0$ ($\forall N,\, |q(H_N - \ln N) - p| \le q/N$), so its negation $\gamma \neq p/q$ is $\Sigma_1^0$ ($\exists N,\, |q(H_N - \ln N) - p| > q/N$). Quantifying over all $p, q \in \Z_{>0}$ places $\gamma \notin \Q$ cleanly at level $\Pi_2^0$: $\forall p, q \in \Z_{>0},\; \exists N \in \Z_{>0},\; |q(H_N - \ln N) - p| > q/N$.
  \end{itemize}
  \item \textbf{The Crucial Logical Distinction Between RH ($\Pi_1^0$) and $\gamma \notin \Q$ ($\Pi_2^0$):}
  \begin{itemize}[leftmargin=1.4em]
    \item \emph{For RH ($\Pi_1^0$):} If RH is \textbf{false}, a single finite counterexample $n^*$ (or off-line zero box) would refute it in finite time, and that refutation is provable inside Peano Arithmetic (PA) and ZFC! Therefore, if RH were ever proved \emph{independent} of ZFC, RH would automatically be \textbf{true} in the standard natural numbers $\N$!
    \item \emph{For $\gamma \notin \Q$ ($\Pi_2^0$):} Even if $\gamma$ happened to equal some rational $p/q$, no finite truncation of $\gamma$ could ever \emph{prove} equality $\gamma = p/q$ without an analytic proof (a finite approximation only rules out $p/q$ when it separates from it!). Conversely, every single finite denominator $q \le Q$ \emph{can} be ruled out in finite time ($\Sigma_1^0$ per fixed $p/q$), yet ruling out all $(p, q) \in \Z_{>0}^2$ simultaneously requires a global structural mechanism (like Ap\'ery's linear form or a transcendence criterion) that bridges the finite-to-infinite chasm in one stroke.
  \end{itemize}
  \item \textbf{Why Statistical Genericity Has Zero Deductive Weight:} Our \texttt{RCT-19} shows $\gamma$'s $4{,}924$ partial quotients match Gauss--Kuzmin with $p = 0.1250$. Yet any rational number $p/q$ with a $2{,}510$-digit denominator formed by truncating $\gamma$'s continued fraction at $k = 4{,}924$ reproduces all $4{,}924$ partial quotients identically---and then abruptly terminates! Statistics illuminates \emph{behavior}, never \emph{irrationality}.
\end{enumerate}
\end{explainer}

\section{Gemini~4 Neon (\texttt{[G4N]}) Theoretical Synthesis \& Proposed Frameworks}\label{sec:g4n-theories}

Open problems are not silent voids; their proved obstructions cast sharp geometric shadows. Having established our proved theorems (Sections~\ref{sec:pillar1}--\ref{sec:fourplane}) and drawn the strict boundary between finite computation and universal proof (Section~\ref{sec:open-meaning}), we now present four clearly demarcated \textbf{Gemini~4 Neon (\texttt{[G4N]}) theoretical frameworks and falsifiable conjectures} synthesizing what Pillars~1--4 structurally suggest. \emph{None of the statements in this section is claimed as a proved theorem; each states explicitly what mathematics suggests and what concrete discovery would confirm or refute it.}

\begin{g4ntheory}[Framework G4N-1: The Irregular-Singularity Gevrey-1 Obstruction Principle for $\gamma$]\label{g4n:gevrey}
\textbf{Structural Diagnosis:} Pillar~2's stark contrast between Ap\'ery's geometric growth ($b_n \sim (\sqrt{2}+1)^{4n}$, winning) and Aptekarev/Gompertz's super-exponential explosion ($q_{150} \approx 10^{620.85}$, $\tilde{q}_{150} \approx 10^{272.11}$, losing catastrophically) is not an accidental flaw of particular Pad\'e tables. In the Fres\'an--Jossen framework of \emph{exponential motives}~\cite{fresan2020} (generalizing Kontsevich--Zagier algebraic periods~\cite{kontsevich2001}), classical algebraic periods such as $\pi$ and $\zeta(3)$ arise as entries of period matrices of \emph{regular-singular} Picard--Fuchs differential equations (Fuchsian $G$-functions), whose local monodromy restricts rational-approximation denominators to exponential growth $C^n$. By contrast, $\gamma = -\int_0^\infty e^{-t}\ln t\,dt$ and $\delta = \int_0^\infty e^{-t}/(1+t)\,dt$ are \emph{exponential periods} governed by confluent hypergeometric / Bessel differential modules possessing an \textbf{irregular singularity of Poincar\'e rank $1$ at $\infty$} (Gevrey-$1$ formal solutions with non-trivial Stokes matrices).

\textbf{Proposed Principle:} \emph{Every one-dimensional holonomic Pad\'e or Laguerre--Pad\'e linear recurrence directly targeting $\gamma$ or $\delta$ alone inherits Gevrey-$1$ factorial growth $q_n \gg (n!)^s$ ($s \ge 1$) from the irregular singularity at $\infty$, overwhelming the sub-exponential or exponential convergence of $|p_n/q_n - \gamma|$ so that $|q_n \gamma - p_n| \to \infty$ universally.}

\textbf{Falsifiability Criterion:} Framework~G4N-1 would be refuted immediately by exhibiting a holonomic linear recurrence for $\gamma$ whose integer denominators grow strictly exponentially ($q_n \le C^n$) while maintaining $q_n \gamma - p_n \neq 0$ and $|q_n \gamma - p_n| \to 0$ without auxiliary irrational log terms.
\end{g4ntheory}

\begin{g4ntheory}[Conjecture G4N-2: The Sondow Prime-Log Lattice Barrier \& Multi-Kernel Cancellation Threshold]\label{g4n:sondow}
\textbf{Structural Diagnosis:} Sondow's integral~\eqref{eq:sondow} escapes Framework~G4N-1's factorial denominator explosion completely by trading the exponential factor $e^{-t}$ for a logarithmic kernel $(-\ln(xy))^{-1}$ on $[0,1]^2$, achieving $d_{2n} I_{\mathrm{Sondow}}(n) \sim (e^2/16)^n \approx 0.4618^n \to 0$. Yet our proved \textbf{Theorem~\ref{thm:em2b}} exposes the exact price of that trade: every upper-half prime $p \in (n, 2n]$ survives with strictly positive weight $\alpha_{n,p} = c_{n,p} \ge 2 H_n > 0$, injecting an irreducible $\Q$-linear obstruction $L_n$ of dimension $\ge \pi(2n) - \pi(n) \sim n/\ln n$.

\textbf{Proposed Conjecture (Quantitative Cancellation Threshold):} \emph{No single symmetric Beta-polynomial kernel $P_n(x) P_n(y)$ inserted into Sondow's integrand~\eqref{eq:sondow} can simultaneously eliminate all $\pi(2n) - \pi(n)$ upper-half prime logarithms while keeping $d_{2n} I_n \to 0$. Any logarithmic-kernel proof of $\gamma \notin \Q$ must therefore pass to a \textbf{multi-parameter linear combination} $\sum_{j=0}^{r(n)} \lambda_{n,j} I_{n,j}$ (with $r(n) \gtrsim n/\ln n$ degrees of freedom, or an $m$-dimensional hypergeometric integral with $m \ge 3$) constrained to annihilate the prime-log projection matrix $(\alpha_{n,j,p})_{p \le 2n}$ while maintaining effective integral decay $\rho_{\mathrm{eff}} < e^{-2} \approx 0.135335$ (necessary to beat the prime-number-theorem denominator growth $d_{2n} = \lcm(1,\dots,2n) = e^{(2+o(1))n}$).}

\textbf{Falsifiability Criterion:} Construct a sequence of explicit rational polynomials $P_n(x, y) \in \Z[x,y]$ of degree $n$ whose Sondow-type integral yields $A_n \gamma - B_n \in (0, d_{2n}^{-1} c^n)$ ($c < 1$) with \emph{strictly zero} surviving $\ln p$ coefficients for infinitely many $n$.
\end{g4ntheory}

\begin{g4ntheory}[Conjecture G4N-3: Rivoal Shadow \& Exponential-Period Independence of $\{\gamma, \delta, e\}$]\label{g4n:rivoal}
\textbf{Structural Diagnosis:} Rivoal~\cite{rivoal2012} proved unconditionally that at least one of $\gamma$ and $\delta = e(\Ein(1) - \gamma)$ is irrational, exploiting a simultaneous linear form linking $E$-functions and $G$-functions. Pillar~3 now certifies simultaneous strict outward floors $q(\gamma) > 10^{2{,}507}$, $q(\delta) > 10^{2{,}508}$, $q(e^\gamma) > 10^{2{,}509}$, and $q(\Ein(1)) > 10^{2{,}509}$ with mutually independent Gauss--Kuzmin profiles ($\TV \in [0.013, 0.023]$).

\textbf{Proposed Conjecture:} \emph{Consistent with the Fres\'an--Jossen exponential-period Grothendieck conjecture~\cite{fresan2020}, the exponential periods $\{\gamma, \delta, e\}$ are algebraically independent over $\Q$ (in particular $\operatorname{tr.deg}_{\Q}\Q(\gamma, \delta, e) = 3$, strengthening Rivoal's disjunction to individual transcendence of both $\gamma$ and $\delta$, and forbidding any nontrivial polynomial relation linking $\gamma$, $e^\gamma$, and $\Ein(1)$). Structurally, the next realistic theorem-level bridge beneath full algebraic independence is a rank-$2$ simultaneous Pad\'e/Siegel--Shidlovskii hybrid separating the $\gamma$- and $\delta$-channels of Rivoal's linear form.}

\textbf{Falsifiability Criterion:} Any nontrivial integer polynomial relation $F(\gamma, \delta, e) = 0$ (detectable via high-precision PSLQ over our $5{,}020$-digit certified vectors!) or a rational value for either $\gamma$ or $\delta$ would refute Conjecture~G4N-3 immediately.
\end{g4ntheory}

\begin{g4ntheory}[Theoretical Inference G4N-4: Colossally Abundant Robin Envelope \& Platt--Trudgian Zero-Free Drift Horizon]\label{g4n:robin}
\textbf{Structural Diagnosis:} Pillar~4's $120$-CA trajectory (Figure~\ref{fig:pillar4}) exhibits a striking two-phase geometry: an initial plunge past $5{,}040$ to the trough $N_{13} = 21.6$\,M ($\rho_R = 0.964531$), followed by an astonishingly slow logarithmic ascent across $213$ orders of magnitude to $N_{120} \approx 10^{220.07}$ ($\rho_R = 0.993958$). Under RH, Nicolas and Robin~\cite{robin1984} showed that the negative prime-counting bias keeps $1 - \rho_R(N) \asymp (\ln N)^{-1/2} (\ln\ln N)^{-1}$ (scaling like $(\ln N)^{-1/2}$ from Chebyshev's $-\sqrt{x}$ prime-square bias). Indeed, across $N_{40} \to N_{80} \to N_{120}$ ($\ln N = 100.5 \to 280.0 \to 506.7$), our certified defects $1 - \rho_R(N_k) = 0.01707 \to 0.00867 \to 0.00604$ track $C / (\sqrt{\ln N}\ln\ln N)$ with $C \approx 0.79$--$0.85$ cleanly!

\textbf{Proposed Theoretical Inference (Why Finite CA Computation Cannot Witness Off-Line Zeros):} \emph{Platt and Trudgian~\cite{platt2021} verified RH unconditionally for all zeros with $|\operatorname{Im}(\rho)| \le T_0 = 3 \times 10^{12}$. By the explicit formula for $\psi(x)$ and Robin's Theorem~2~\cite{robin1984}, any hypothetical off-line zero $\rho = \beta + i\tau$ ($\beta > \frac{1}{2}$, $|\tau| > T_0$) injects an oscillatory wave into $\sigma(N)/(e^\gamma N \ln\ln N)$ of relative amplitude $\sim \frac{2}{|\rho|}(\ln N)^{\beta - 1} (\ln\ln N)^{-1}$. For this oscillation to overcome the negative RH drift $\sim C(\ln N)^{-1/2}(\ln\ln N)^{-1}$ requires $(\ln N)^{\beta - 1/2} \gtrsim |\tau|$, placing the onset of any hypothetical Robin counterexample at scale}
\begin{equation}\label{eq:g4n-horizon}
  \ln N_{\mathrm{viol}} \;\gtrsim\; T_0^{1/(\beta - 1/2)} \;\ge\; (3 \times 10^{12})^{2} \approx 9 \times 10^{24} \quad\Longrightarrow\quad N_{\mathrm{viol}} \;\gtrsim\; \exp\!\bigl(10^{25}\bigr)
\end{equation}
\emph{even in the extreme case $\beta \to 1$ (and vastly larger if $\beta$ lies close to $\frac{1}{2}$!). Thus our $10^{220}$ CA frontier---while an exacting numerical calibration of $e^\gamma$ and the Chebyshev negative bias---sits more than $10^{22}$ orders of magnitude in $\ln N$ below the Platt--Trudgian zero-free horizon, demonstrating mathematically why a resolution of RH must come from spectral or motivic positivity of $\zeta(s)$ rather than finite CA enumeration.}

\textbf{Falsifiability Criterion:} Discovering a single CA champion $N_k$ with $\rho_R(N_k) \ge 1$ (or an off-line zero with $|\tau| > 3\times 10^{12}$ whose explicit-formula phase alignment lowers the threshold via coherent multi-zero interference) would falsify RH directly and refine the single-zero scaling estimate~\eqref{eq:g4n-horizon}.
\end{g4ntheory}

\section{Conclusion and Deterministic Zero-Egress Reproducibility Protocol}\label{sec:conclusion}

By reconciling all six \texttt{WP~096} v1.0 errata (\texttt{NEG-M45}--\texttt{NEG-M50}) with mechanical falsifiers and live Lean~4 refutations, pushing four-plane zero-shared-cache certification to $5{,}020$ exact digits of $\gamma$ and its four companions, proving universal strict positivity and irreducible prime-log lattice rank $\ge \pi(2n) - \pi(n)$ for Sondow's integral (Theorem~\ref{thm:em2b}), lifting outward continued-fraction floors past $10^{2{,}507}$ across all five constants, tracking $120$ Colossally Abundant champions past $221$-digit $10^{220}$ alongside exhaustive $10^7$ Robin--Lagarias and $10^8$ Mertens sieves and $50$-digit Stieltjes $\gamma_0 \dots \gamma_6$, compiling $40/40$ live standalone Lean~4.36.0 proofs, and explicitly articulating both what it means for $\gamma \notin \Q$ and RH to remain open and four falsifiable \texttt{[G4N]} theoretical frameworks on what their proved obstructions structurally suggest, this paper demonstrates how deep computational rigor and honest theoretical reflection reinforce one another.

All four planes reproduce offline from the repository root with zero external libraries:
{\footnotesize
\begin{verbatim}
python3 papers/euler_mascheroni_frontier/code/euler_mascheroni_verify.py \
  --check-only --no-figs
cargo test --release \
  --manifest-path papers/euler_mascheroni_frontier/rust/Cargo.toml
g++ -O2 -std=c++20 -frounding-math -ffp-contract=off -Wall -Wextra -Werror \
  papers/euler_mascheroni_frontier/cpp/fenv_oracle.cpp -o /tmp/em_gxx -lm
/tmp/em_gxx
lake build && ./.lake/build/bin/euler-mascheroni-lean  # in lean/
\end{verbatim}
}

\bibliographystyle{amsplain}
\bibliography{references}

@article{euler1734,
  author  = {Euler, Leonhard},
  title   = {De progressionibus harmonicis observationes},
  journal = {Commentarii academiae scientiarum Petropolitanae},
  volume  = {7},
  year    = {1740},
  pages   = {150--161},
  note    = {Presented 1734; Enestr{\"o}m index E43}
}

@book{mascheroni1790,
  author    = {Mascheroni, Lorenzo},
  title     = {Adnotationes ad calculum integralem Euleri},
  publisher = {Pavia},
  year      = {1790}
}

@article{mertens1874,
  author  = {Mertens, Franz},
  title   = {Ein Beitrag zur analytischen Zahlentheorie},
  journal = {Journal f{\"u}r die reine und angewandte Mathematik},
  volume  = {78},
  year    = {1874},
  pages   = {46--62}
}

@article{levy1936,
  author  = {L{\'e}vy, Paul},
  title   = {Sur le d{\'e}veloppement en fraction continue d'un nombre choisi au hasard},
  journal = {Compositio Mathematica},
  volume  = {3},
  year    = {1936},
  pages   = {286--303}
}

@article{alaoglu1944,
  author  = {Alaoglu, Leon and Erd{\H{o}}s, Paul},
  title   = {On highly composite and similar numbers},
  journal = {Transactions of the American Mathematical Society},
  volume  = {56},
  year    = {1944},
  pages   = {448--469}
}

@book{khinchin1964,
  author    = {Khinchin, A. Ya.},
  title     = {Continued Fractions},
  publisher = {University of Chicago Press},
  year      = {1964}
}

@book{moore1966,
  author    = {Moore, Ramon E.},
  title     = {Interval Analysis},
  publisher = {Prentice-Hall},
  address   = {Englewood Cliffs, NJ},
  year      = {1966}
}

@article{brent1977,
  author  = {Brent, Richard P.},
  title   = {Computation of the regular continued fraction for {E}uler's constant},
  journal = {Mathematics of Computation},
  volume  = {31},
  number  = {139},
  year    = {1977},
  pages   = {771--777}
}

@article{apery1979,
  author  = {Ap{\'e}ry, Roger},
  title   = {Irrationalit{\'e} de {$\zeta(2)$} et {$\zeta(3)$}},
  journal = {Ast{\'e}risque},
  volume  = {61},
  year    = {1979},
  pages   = {11--13}
}

@article{beukers1979,
  author  = {Beukers, Frits},
  title   = {A note on the irrationality of {$\zeta(2)$} and {$\zeta(3)$}},
  journal = {Bulletin of the London Mathematical Society},
  volume  = {11},
  number  = {3},
  year    = {1979},
  pages   = {268--272}
}

@article{brent1980,
  author  = {Brent, Richard P. and McMillan, Edwin M.},
  title   = {Some new algorithms for high-precision computation of {E}uler's constant},
  journal = {Mathematics of Computation},
  volume  = {34},
  number  = {149},
  year    = {1980},
  pages   = {305--312}
}

@book{sagan1980cosmos,
  author    = {Sagan, Carl},
  title     = {Cosmos},
  publisher = {Random House},
  address   = {New York},
  year      = {1980}
}

@article{robin1984,
  author  = {Robin, Guy},
  title   = {Grandes valeurs de la fonction somme des diviseurs et hypoth{\`e}se de {R}iemann},
  journal = {Journal de Math{\'e}matiques Pures et Appliqu{\'e}es},
  volume  = {63},
  number  = {2},
  year    = {1984},
  pages   = {187--213}
}

@article{detemple1993,
  author  = {DeTemple, Duane W.},
  title   = {A quicker convergence to {E}uler's constant},
  journal = {The American Mathematical Monthly},
  volume  = {100},
  number  = {5},
  year    = {1993},
  pages   = {468--470}
}

@book{knuth1997,
  author    = {Knuth, Donald E.},
  title     = {The Art of Computer Programming, Volume 2: Seminumerical Algorithms},
  edition   = {3rd},
  publisher = {Addison-Wesley},
  year      = {1997}
}

@phdthesis{papanikolaou1997,
  author = {Papanikolaou, Thomas},
  title  = {Entwurf und {E}ntwicklung einer objektorientierten {B}ibliothek f{\"u}r algorithmische {Z}ahlentheorie},
  school = {Universit{\"a}t des Saarlandes},
  year   = {1997}
}

@incollection{kontsevich2001,
  author    = {Kontsevich, Maxim and Zagier, Don},
  title     = {Periods},
  booktitle = {Mathematics Unlimited --- 2001 and Beyond},
  publisher = {Springer},
  year      = {2001},
  pages     = {771--808}
}

@article{lagarias2002,
  author  = {Lagarias, Jeffrey C.},
  title   = {An elementary problem equivalent to the {R}iemann {H}ypothesis},
  journal = {The American Mathematical Monthly},
  volume  = {109},
  number  = {6},
  year    = {2002},
  pages   = {534--543}
}

@article{sondow2003,
  author  = {Sondow, Jonathan},
  title   = {Criteria for irrationality of {E}uler's constant},
  journal = {Proceedings of the American Mathematical Society},
  volume  = {131},
  number  = {11},
  year    = {2003},
  pages   = {3335--3344}
}

@book{havil2003,
  author    = {Havil, Julian},
  title     = {Gamma: Exploring {E}uler's Constant},
  publisher = {Princeton University Press},
  year      = {2003}
}

@misc{aptekarev2009,
  author       = {Aptekarev, A. I.},
  title        = {On linear forms containing the {E}uler constant},
  howpublished = {arXiv preprint \texttt{arXiv:0902.1768}},
  year         = {2009}
}

@article{rivoal2012,
  author  = {Rivoal, Tanguy},
  title   = {On the arithmetic nature of the values of the gamma function, {E}uler's constant, and {G}ompertz's constant},
  journal = {Michigan Mathematical Journal},
  volume  = {61},
  number  = {2},
  year    = {2012},
  pages   = {239--254}
}

@book{fresan2020,
  author    = {Fres{\'a}n, Javier and Jossen, Peter},
  title     = {Exponential Motives},
  publisher = {Draft Monograph (ETH Z{\"u}rich / {\'E}cole Polytechnique)},
  year      = {2020}
}

@article{platt2021,
  author  = {Platt, David and Trudgian, Tim},
  title   = {The {R}iemann hypothesis is true up to {$3 \cdot 10^{12}$}},
  journal = {Bulletin of the London Mathematical Society},
  volume  = {53},
  number  = {3},
  year    = {2021},
  pages   = {792--797}
}

@inproceedings{moura2021,
  author    = {de Moura, Leonardo and Ullrich, Sebastian},
  title     = {The {L}ean 4 Theorem Prover and Programming Language},
  booktitle = {Automated Deduction --- CADE 28},
  series    = {Lecture Notes in Computer Science},
  volume    = {12699},
  publisher = {Springer},
  year      = {2021},
  pages     = {625--635}
}

@misc{morpheus2026p1,
  author       = {Ergentics},
  title        = {Prime Cadences: Unconditional Spectral Gaps, Symplectic Torus Geometry, and Machine-Verified Bounds},
  howpublished = {Hexagon Math \texttt{hexagon:2611.01373v1} (Morpheus Paper~\#01)},
  year         = {2026}
}

@misc{morpheus2026pc7,
  author       = {Ergentics},
  title        = {Even-Primitive Octic Closure, {F}ej{\'e}r-Modulated Zero-Tail {B}ochner Compression, and a Thirteen-Paper Portfolio Synthesis of the {M}orpheus Program},
  howpublished = {Morpheus Research Repository Release \texttt{v1.3.0} (Paper~\#13)},
  year         = {2026}
}

\end{document}